\documentclass[a4paper,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,latexsym,mathtools,mathrsfs,geometry,enumitem,xcolor,hyperref,microtype,needspace}
\hypersetup{hidelinks,pdftitle={Strong Weak Compact Generation of Mixed-Product Lipschitz-Free Spaces},pdfauthor={Sasuke Kano}}
\newcommand{\bibdoi}[1]{\newline\textup{DOI: }\href{https://doi.org/#1}{\nolinkurl{#1}}}
\title[Strong weak compact generation of free spaces]{Strong weak compact generation of mixed-product Lipschitz-free spaces}
\author{Sasuke Kano}
\address{Department of Mathematics, Faculty of Science Division I, Tokyo University of Science, 1-3 Kagurazaka, Shinjuku-ku, Tokyo 162-8601, Japan}
\email{0427.sassu.k@gmail.com}
\subjclass[2020]{Primary 46B20; Secondary 46B03, 46B50, 03E15, 46T99}
\keywords{Lipschitz-free space, strongly weakly compactly generated space,
property $(K)$, Banach-space isomorphism, Cantor--Bendixson rank,
descriptive set theory}
\date{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\FreeSpace}{\mathcal F}
\newcommand{\Real}{\mathbb R}
\newcommand{\Integers}{\mathbb Z}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\Id}{\operatorname{Id}}
\newcommand{\cc}{\overset{c}{\hookrightarrow}}
\allowdisplaybreaks[1]
\begin{document}
\baselineskip=17pt
\begin{abstract}
We characterize strong weak compact generation and Kwapie\'{n}'s
property $(K)$ for Lipschitz-free spaces over $\Real\times D$, where
$D$ is a nonempty subset of $\Real$, showing that both are equivalent to
the countability of $\overline D$. Using descriptive set theory, we
prove that the family of spaces $\FreeSpace(\Real\times K)$, with $K$ a nonempty
countable compact subset of $[0,1]$, contains at least $\aleph_1$
distinct Banach-space isomorphism classes, despite all its members
being strongly weakly compactly generated.
We also obtain uncountably many complemented intermediate
isomorphism classes between $\FreeSpace(\Real\times\Integers)$ and $\FreeSpace(\Real^2)$.
\end{abstract}

\maketitle
\baselineskip=17pt

\section{Introduction}
\subsection{Motivation and background}

For a pointed metric space $M$, the Lipschitz-free space $\FreeSpace(M)$ is a
Banach space which contains an isometric copy of $M$ and has the
universal property of linearizing Lipschitz maps. We refer to
\cite{ArensEells,GodefroyKalton} for the background of these spaces.
A bi-Lipschitz equivalence between two metric spaces $M$ and $N$
induces a Banach-space isomorphism between $\FreeSpace(M)$ and $\FreeSpace(N)$,
but the converse does not hold in general. Even when the underlying
metric spaces are Banach spaces, the isomorphism class of the free
space does not determine their Lipschitz structure. For instance,
Dutrieux and Ferenczi \cite{DutrieuxFerenczi} showed that
$\FreeSpace(C(K))\cong\FreeSpace(c_0)$ for every infinite compact metric space $K$,
although $C(K)$ and $c_0$ need not be bi-Lipschitz equivalent.
It is therefore natural to ask which properties of a metric space
are reflected in the Banach-space structure of its free space and
which are lost when one passes to Banach-space isomorphism.

One direction of this problem is to characterize geometric or
topological properties of a metric space in terms of isomorphic
invariants of its free space. An important result in this direction
is due to Aliaga, Gartland, Petitjean and Proch\'azka \cite{AGPP}:
for every complete metric space $M$, the Radon--Nikod\'ym property
and the Schur property of $\FreeSpace(M)$ are both equivalent to pure
$1$-unrectifiability of $M$. In particular, the absence of
bi-Lipschitz copies of positive-measure subsets of the real line can
be characterized by classical Banach-space properties. However,
these two properties do not distinguish the free spaces over the
products $\Real\times D$, where $D$ is a nonempty subset of $\Real$,
since the completion of each such product contains an isometric copy
of $\Real$.
In this paper we study two other isomorphic invariants, strong weak
compact generation (SWCG) and Kwapie\'n's property $(K)$, and show
that they characterize the countability of the closure of $D$.

A second direction is to study the diversity of Banach-space
isomorphism classes within a given family of Lipschitz-free spaces.
Even when the free spaces over a family of metric spaces are all
isomorphic, taking a product with a fixed metric space may lead to
very different isomorphism classes. We investigate this phenomenon
for products of the real line with countable compact subsets of
$\Real$. We also consider the problem of counting isomorphism classes
from the point of view of descriptive set theory. Bossard \cite{Bossard} developed a standard Borel coding of separable
Banach spaces. Ferenczi, Louveau and Rosendal \cite{FLR} showed that
the isomorphism relation on separable Banach spaces is a complete
analytic equivalence relation. More recently, Smith \cite{Smith2026}
proved that the class of complete separable metric spaces whose free
space is isomorphic to Pe\l czy\'nski's universal basis space is
$\boldsymbol{\Sigma}^1_1$-complete, with respect to a suitable coding
of metric spaces.

\subsection{Main results}

Aliaga and Medina \cite[Proposition~3.14]{AliagaMedina} proved that,
for positive integers $n$ and $m$,
\[
\FreeSpace(\Real^n\times\Integers^m)\cong
\FreeSpace(\Real^n)\oplus\FreeSpace(\Integers^{n+m}).
\]
Using this decomposition, Kania and K\k{a}kol
\cite[Theorem~B]{KK} showed that $\FreeSpace(\Real^n\times\Integers^m)$ is SWCG
if and only if it has property $(K)$, and that these conditions hold
precisely when $n\le 1$. We consider the case in which the integer
factor is replaced by an arbitrary nonempty subset $D$ of the real
line. Our first main result, Theorem~\ref{thm:characterization},
states that
\[
\begin{aligned}
\overline D\text{ is countable}
&\quad\Longleftrightarrow\quad \FreeSpace(\Real\times D)\text{ is SWCG}\\
&\quad\Longleftrightarrow\quad \FreeSpace(\Real\times D)\text{ has property }(K).
\end{aligned}
\]
The proof of sufficiency combines decomposition methods, including
Kalton's decomposition theorem \cite{Kalton}, with transfinite
induction on the Cantor--Bendixson rank. For necessity, we use a
result of Kania and K\k{a}kol \cite[Theorem~A]{KK}.

By Aliaga's theorem \cite[Theorem~3.7]{AliagaNonporous}, $\Lip_0(\Real\times\Integers)\cong\Lip_0(\Real^2)$.
The question of whether $\FreeSpace(\Real\times\Integers)$ and $\FreeSpace(\Real^2)$ are
isomorphic was raised by Aliaga \cite[Question~5]{AliagaNonporous}.
Kania and K\k{a}kol \cite{KK} gave a negative answer by proving the
stronger assertion that $\FreeSpace(\Real^2)$ does not embed isomorphically into
$\FreeSpace(\Real\times\Integers)$. As a consequence of our characterization, we
obtain a more general nonembedding result: if $D,E\subset\Real$ are
nonempty, $\overline D$ is countable and $\overline E$ is uncountable,
then
\[
\FreeSpace(\Real\times E)\not\hookrightarrow\FreeSpace(\Real\times D)
\qquad\text{(Corollary~\ref{cor:nonembedding}).}
\]
We next investigate the diversity of isomorphism classes within the
family of mixed-product free spaces that are SWCG.

By a result of Godard \cite{Godard}, $\FreeSpace(K)$ is linearly isometric
to $\ell_1$ for every infinite countable compact subset $K$ of $\Real$.
On the other hand, Basset \cite{Basset} proved that there are
uncountably many pairwise non-isomorphic free spaces over purely
$1$-unrectifiable metric spaces, using the weak-fragmentability
index. Basset, Lancien and Proch\'azka \cite{BLP} obtained the same
conclusion for free spaces over countable, complete and discrete
metric spaces, using the dentability index. In this paper, we consider products of the real line with countable
compact subsets of $[0,1]$. More precisely, if $\mathcal C$ denotes the family
of all nonempty countable compact subsets of $[0,1]$, then
Theorem~\ref{thm:many-nonisomorphic} gives
\[
\aleph_1\le
\left|\{\FreeSpace(\Real\times K):K\in\mathcal C\}/\cong\right|
\le 2^{\aleph_0}.
\]
Thus, taking the product with the real line gives rise to uncountably
many isomorphism classes, even though all the resulting free spaces
are SWCG. Instead of distinguishing these spaces by an ordinal-valued
Banach-space invariant, we combine descriptive set theory on the space
of compact subsets of $[0,1]$ with that on the space of separable
Banach spaces. We show that the map $K\mapsto\FreeSpace(\Real\times K)$ is
Borel measurable and use the analyticity of the
isomorphism relation on separable Banach spaces \cite{Bossard}, together
with the nonanalyticity of $\mathcal C$ \cite[Theorem~27.5]{Kechris}.
The characterization in Theorem~\ref{thm:characterization} is essential
to this argument.

Finally, we study the isomorphism classes between two given free
spaces with respect to complemented embeddings. By
Corollary~\ref{cor:intermediate-isomorphism-classes}, for every
nonempty $A\subset\Real$ with countable closure there are at least
$\aleph_1$ pairwise non-isomorphic spaces of the form
$\FreeSpace(\Real\times D)$, with $D$ nonempty, countable and closed, such that
\[
\FreeSpace(\Real\times A)\cc\FreeSpace(\Real\times D)\cc\FreeSpace(\Real^2),
\]
and none of these spaces is isomorphic to either endpoint. Taking
$A=\Integers$ gives uncountably many intermediate isomorphism classes between
$\FreeSpace(\Real\times\Integers)$ and $\FreeSpace(\Real^2)$. Smith \cite[Problem~3.9]{Smith2026} asked whether there
are continuum many pairwise non-isomorphic Lipschitz-free spaces
over separable metric spaces. It remains open whether continuum many
isomorphism classes can be obtained in ZFC within the family
$\{\FreeSpace(\Real\times K):K\in\mathcal C\}$.

\subsection{Notation}

All Banach spaces are real. We use $\mathbb N=\{1,2,\ldots\}$,
write $|A|$ for the cardinality of a set $A$, and write $\overline A$
for its closure in the ambient space. The symbols $\aleph_0$ and
$\aleph_1$ denote the cardinalities of $\mathbb N$ and the first
uncountable ordinal $\omega_1$, respectively. For a Banach space $X$, $X^*$
denotes its dual and $B_X$ its closed unit ball. For Banach spaces
$X$ and $Y$, we write $X\cong Y$ if they are linearly isomorphic,
$X\hookrightarrow Y$ if $X$ embeds isomorphically into $Y$, and
$X\cc Y$ if $X$ is isomorphic to a complemented subspace of $Y$.
We explicitly indicate when an isomorphism is isometric. For a
countable family $(X_i)_{i\in I}$, we write
$\bigl(\bigoplus_{i\in I}X_i\bigr)_{\ell_1}$ for its $\ell_1$-sum;
we use $X\oplus_1 Y$ in the case of two spaces. An operator between
Banach spaces is understood to be bounded and linear, and $\Id$
denotes the identity map or identity operator on the space in question.

For a metric space $(M,d)$ and a nonempty subset $A\subset M$, put
$\operatorname{dist}(p,A)=\inf_{a\in A}d(p,a)$; we also use the
notation $d_M(p,A)$ for this distance. For nonempty sets $A,B\subset M$,
$\operatorname{dist}(A,B)=\inf_{a\in A,b\in B}d(a,b)$. We denote by
$B_M(p,r)$ the open ball with centre $p$ and radius $r>0$. The symbol
$\Lip(f)$ denotes the optimal Lipschitz constant of a Lipschitz map
$f$. We write $\Lip_0(M)$ and $\FreeSpace(M)$ for the Lipschitz space and the
Lipschitz-free space over a pointed metric space $M$, respectively,
as defined in Section~2.1. We use $d_H$ for the Hausdorff distance, allowing the value $\infty$
for unbounded closed sets. Unless otherwise specified, subsets of
$\Real$ carry the usual metric, and products of metric spaces carry the
sum metric. The sum and $\ell_2$-product metrics are bi-Lipschitz
equivalent, so this choice does not affect the Banach-space
isomorphism classes of their Lipschitz-free spaces.

\section{Preliminaries}
\subsection{Lipschitz-free spaces and strong weak compact generation}
For a pointed metric space $(M,o)$, let
\[
\begin{gathered}
\Lip_0(M)=\{f:M\to\Real:f(o)=0,\ \|f\|_{\Lip}<\infty\},\\
\|f\|_{\Lip}=\sup_{p\ne q}\frac{|f(p)-f(q)|}{d(p,q)}.
\end{gathered}
\]
For $p\in M$ put $\delta_p(f)=f(p)$ and define
\[
\FreeSpace(M)=\overline{\operatorname{span}}\{\delta_p:p\in M\}\subset\Lip_0(M)^*.
\]
The space $\FreeSpace(M)$ is called the \emph{Lipschitz-free space} over $M$,
also known as the \emph{Arens--Eells space}; see
\cite{ArensEells,GodefroyKalton}.
Then $\delta_o=0$ and
\[
\|\delta_p-\delta_q\|_{\FreeSpace(M)}=d(p,q)\qquad(p,q\in M).
\]
The dual space of $\FreeSpace(M)$ is canonically isometric to $\Lip_0(M)$.

Every base-point-preserving Lipschitz map $f:(M,o)\to(N,o')$ has a unique linearization
\[
\widehat f:\FreeSpace(M)\to\FreeSpace(N),\qquad
\widehat f\delta_p=\delta_{f(p)},\qquad
\|\widehat f\|=\Lip(f).
\]
For composable maps, $\widehat{g\circ f}=\widehat g\widehat f$. A pointed isometric embedding induces a linear isometric embedding of the corresponding free spaces. Changing the base point does not affect the Lipschitz-free space up to a canonical linear isometry.

Throughout the paper, $X\times D$ is equipped with the sum metric
\[
d((x,t),(z,s))=d_X(x,z)+d_D(t,s).
\]
For $x,z\in X$ and $t,s\in D$, we have
\[
\begin{aligned}
\bigl(d_X(x,z)^2+d_D(t,s)^2\bigr)^{1/2}
&\le d((x,t),(z,s))\\
&\le \sqrt{2}\,\bigl(d_X(x,z)^2+d_D(t,s)^2\bigr)^{1/2}.
\end{aligned}
\]
Thus the sum metric and the $\ell_2$-product metric are bi-Lipschitz
equivalent and induce isomorphic Lipschitz-free spaces by linearization.
Lipschitz-free spaces are invariant under completion. In particular,
for every nonempty $D\subset\Real$, the inclusion
$\Real\times D\subset\Real\times\overline D$ induces a surjective
linear isometry
\[
\FreeSpace(\Real\times D)\cong\FreeSpace(\Real\times\overline D).
\]

\begin{definition}
A Banach space $X$ is \emph{strongly weakly compactly generated} (SWCG) if there is an absolutely convex weakly compact set $G\subset X$ such that, for every weakly compact $W\subset X$ and every $\varepsilon>0$, some integer $m\ge1$ satisfies
\[
W\subset mG+\varepsilon B_X.
\]
The space $X$ has \emph{Kwapie\'{n}'s property $(K)$} if every weak$^*$-null sequence $(f_n)\subset X^*$ admits a convex block subsequence
\[
g_j=\sum_{n\in I_j}a_nf_n,\qquad a_n\ge0,\qquad
\sum_{n\in I_j}a_n=1,\qquad \max I_j<\min I_{j+1},
\]
where each $I_j$ is a nonempty finite subset of $\mathbb N$, such that
\[
\lim_{j\to\infty}\sup_{x\in W}|g_j(x)|=0
\]
for every weakly compact set $W\subset X$.
\end{definition}

The notion of SWCG was introduced by Schl\"uchtermann and Wheeler
\cite{SW} as a strengthening of weak compact generation. Recall that
a Banach space $X$ is weakly compactly generated (WCG) if
\[
X=\overline{\operatorname{span}}K
\]
for some weakly compact set $K\subset X$. Every SWCG Banach space is
WCG, but the converse fails in general.

\begin{proposition}\label{prop:standard}
The following statements hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item \textup{Schl\"uchtermann--Wheeler~\cite[2.3]{SW}.}
Every separable Banach space $X$ with the Schur property,
\[
x_n\rightharpoonup x\quad\Longrightarrow\quad\|x_n-x\|\longrightarrow0,
\]
is SWCG.
\item \textup{Schl\"uchtermann--Wheeler~\cite[2.3]{SW}.}
The space $L^1[0,1]$ is SWCG.
\item \textup{Schl\"uchtermann--Wheeler~\cite[Proposition 2.9]{SW}.}
If $X_n$ is SWCG for each $n\ge1$, then so is
\[
\left(\bigoplus_{n=1}^{\infty}X_n\right)_{\ell_1}
=\left\{(x_n):\sum_{n=1}^{\infty}\|x_n\|<\infty\right\},
\qquad\|(x_n)\|=\sum_n\|x_n\|.
\]
\item Every Banach space isomorphic to a complemented subspace of an SWCG space is SWCG (as follows directly from the definition).
\item \textup{Avil\'es--Rodr\'iguez~\cite[Corollary 2.3]{AR}.}
Every closed subspace of an SWCG Banach space has property $(K)$; in particular every SWCG space has property $(K)$.
\end{enumerate}
\end{proposition}

\subsection{Finite fibres and dyadic localization}
We begin by recalling a theorem of Kania and K\k{a}kol that will be used to treat the case of finite fibres.

\begin{theorem}[Kania--K\k{a}kol, Theorem B~\cite{KK}]\label{thm:KK}
Let $n,m\ge0$ be integers. The following statements are equivalent:
\[
\begin{aligned}
&\FreeSpace(\Real^n\times\Integers^m)\text{ is SWCG};\\
&\FreeSpace(\Real^n\times\Integers^m)\text{ has property }(K);\\
&n\le1.
\end{aligned}
\]
The product in the original theorem is equipped with its Euclidean metric.
\end{theorem}

\begin{lemma}\label{lem:finite}
For every nonempty finite set $F\subset\Real$, one has
\[
\FreeSpace(\Real\times F)\cc\FreeSpace(\Real\times\Integers),
\qquad\FreeSpace(\Real\times F)\text{ is SWCG}.
\]
\end{lemma}
\begin{proof}
Write $F=\{t_1<\cdots<t_m\}$ and choose the base points $(0,t_1)$ in $\Real\times F$ and $(0,1)$ in both $\Real\times\{1,\ldots,m\}$ and $\Real\times\Integers$.

Suppose first that $m\ge2$. Define
$f:\Real\times F\to\Real\times\{1,\ldots,m\}$ by
\[
f(x,t_i)=(x,i).
\]
As $F$ is finite and its elements are distinct,
\[
0<c:=\min_{1\le i<j\le m}\frac{j-i}{t_j-t_i}
\le C:=\max_{1\le i<j\le m}\frac{j-i}{t_j-t_i}<\infty.
\]
For all $i,j$, $c|t_i-t_j|\le|i-j|\le C|t_i-t_j|$, whence
\begin{align*}
 d(f(x,t_i),f(y,t_j))
 &=|x-y|+|i-j|\\
 &\le\max\{1,C\}\bigl(|x-y|+|t_i-t_j|\bigr),\\
 d(f(x,t_i),f(y,t_j))
 &=|x-y|+|i-j|\\
 &\ge\min\{1,c\}\bigl(|x-y|+|t_i-t_j|\bigr).
\end{align*}
Thus $f$ is a base-point-preserving bi-Lipschitz bijection. By linearization,
\[
\widehat{f^{-1}}\widehat f=\Id,
\qquad\widehat f\widehat{f^{-1}}=\Id,
\qquad\|\widehat f\|\le\max\{1,C\},
\qquad\|\widehat{f^{-1}}\|\le\frac1{\min\{1,c\}}.
\]
Consequently,
\[
\FreeSpace(\Real\times F)\cong\FreeSpace(\Real\times\{1,\ldots,m\}).
\]

Define
\[
q:\Integers\to\{1,\ldots,m\},\qquad q(n)=\min\{m,\max\{1,n\}\}.
\]
The function $q$ is nondecreasing and satisfies
\[
0\le q(j+1)-q(j)\le1\qquad(j\in\Integers).
\]
If $n<l$, then
\[
0\le q(l)-q(n)
=\sum_{j=n}^{l-1}\bigl(q(j+1)-q(j)\bigr)
\le\sum_{j=n}^{l-1}1=l-n.
\]
Hence $|q(n)-q(l)|\le|n-l|$ for all $n,l\in\Integers$. Define
\[
R:\Real\times\Integers\to\Real\times\{1,\ldots,m\},\qquad R(x,n)=(x,q(n)).
\]
For any $(x,n),(y,l)\in\Real\times\Integers$,
\[
\begin{aligned}
d(R(x,n),R(y,l))
&=|x-y|+|q(n)-q(l)|\\
&\le|x-y|+|n-l|=d((x,n),(y,l)).
\end{aligned}
\]
Since $q(i)=i$ for $1\le i\le m$, the map $R$ is a $1$-Lipschitz retraction. If $j$ is the canonical inclusion, then $Rj=\Id$, and hence
\[
\widehat R\widehat j=\Id_{\FreeSpace(\Real\times\{1,\ldots,m\})},
\qquad\|\widehat R\|\le1,\qquad\|\widehat j\|=1.
\]
Thus $\FreeSpace(\Real\times\{1,\ldots,m\})$ is isomorphic to a complemented subspace of $\FreeSpace(\Real\times\Integers)$. Since $\FreeSpace(\Real\times F)\cong\FreeSpace(\Real\times\{1,\ldots,m\})$, the required complemented embedding follows for $m\ge2$.

If $m=1$, the map $f(x,t_1)=(x,1)$ is an isometry, and the same formula for $q$ gives $q(n)=1$ for every $n\in\Integers$. Thus the complemented embedding also holds in this case.

By Theorem~\ref{thm:KK} with $n=m=1$, the free space over $\Real\times\Integers$ with its Euclidean metric is SWCG. For $a,b\in\Real$,
\[
\sqrt{a^2+b^2}\le|a|+|b|\le\sqrt2\sqrt{a^2+b^2}.
\]
Thus the Euclidean and sum metrics are bi-Lipschitz equivalent and induce isomorphic free spaces. Proposition~\ref{prop:standard}(iv) now shows that $\FreeSpace(\Real\times F)$ is SWCG.
\end{proof}

We use the metric quotient obtained by collapsing a subset to a point,
as in \cite[Section~2.2]{Kaufmann}. We recall the corresponding
decomposition theorem for later use.

Let $(M,0)$ be a pointed metric space and let $A\subset M$ contain $0$. Define
\[
M/A=(M\setminus\overline A)\sqcup\{*\},
\]
where $*$ is a new point, and let
\[
\begin{aligned}
\pi:M&\longrightarrow M/A,\\
\pi(p)&=
\begin{cases}
*,&p\in\overline A,\\
p,&p\notin\overline A.
\end{cases}
\end{aligned}
\]
Equip $M/A$ with the metric
\[
d_{M/A}(\pi(p),\pi(q))
=\min\{d_M(p,q),d_M(p,A)+d_M(q,A)\}.
\]
In particular,
\[
d_{M/A}(\pi(p),*)=d_M(p,A).
\]
We regard $M/A$ as a pointed metric space with base point $*$.

\begin{theorem}[Kaufmann, Lemma 2.2~\cite{Kaufmann}]\label{thm:Kaufmann}
Let $(M,0)$ be a pointed metric space and let $A\subset M$ contain $0$. Suppose that there is a bounded linear extension operator
\[
E:\Lip_0(A)\longrightarrow\Lip_0(M)
\]
satisfying $(Ef)|_A=f$ for every $f\in\Lip_0(A)$ and preserving pointwise convergence (that is, pointwise convergence of a net $f_\lambda\to f$ on $A$ implies pointwise convergence $Ef_\lambda\to Ef$ on $M$). Then
\[
\FreeSpace(M)\cong\FreeSpace(A)\oplus_1\FreeSpace(M/A)
\]
with an isomorphism $U$ for which
\[
\|U\|\,\|U^{-1}\|\le(1+\|E\|)^2.
\]
\end{theorem}

\begin{lemma}\label{lem:collapse}
Let $(Y,y_0)$ and $(D,o)$ be pointed metric spaces, equipped with the sum
metric on $Y\times D$, and put
\[
Q=(Y\times D)/(Y\times\{o\}).
\]
Let $\pi:Y\times D\to Q$ be the quotient map and let $*$ be the collapsed
point. For $(y,t),(z,s)\in Y\times D$,
\begin{align*}
d_Q(\pi(y,t),\pi(z,s))
 &=\min\{d_Y(y,z)+d_D(t,s),\,d_D(t,o)+d_D(s,o)\},\\
d_Q(\pi(y,t),*)&=d_D(t,o).
\end{align*}
There is an isomorphism
\[
U:\FreeSpace(Y\times D)\longrightarrow\FreeSpace(Y)\oplus_1\FreeSpace(Q)
\]
for which
\[
\|U\|\le2,\qquad\|U^{-1}\|\le2.
\]
\end{lemma}
\begin{proof}
By the sum metric, for every $(y,t)\in Y\times D$,
\begin{align*}
d((y,t),Y\times\{o\})
 &=\inf_{z\in Y}d((y,t),(z,o))\\
 &=\inf_{z\in Y}\bigl(d_Y(y,z)+d_D(t,o)\bigr)\\
 &=d_D(t,o),
\end{align*}
since the infimum is attained when $z=y$. The definition of the
quotient metric now gives
\begin{align*}
d_Q(\pi(y,t),\pi(z,s))
 &=\min\bigl\{d((y,t),(z,s)),\\
 &\hspace{26mm}d((y,t),Y\times\{o\})+d((z,s),Y\times\{o\})\bigr\}\\
 &=\min\bigl\{d_Y(y,z)+d_D(t,s),\,
                  d_D(t,o)+d_D(s,o)\bigr\}.
\end{align*}
\[
d_Q(\pi(y,t),*)
 =d\bigl((y,t),Y\times\{o\}\bigr)
 =d_D(t,o).
\]

Define $R:Y\times D\to Y\times\{o\}$ by $R(y,t)=(y,o)$. Then
\begin{align*}
d(R(y,t),R(z,s))
 &=d_Y(y,z)\\
 &\le d_Y(y,z)+d_D(t,s)\\
 &=d((y,t),(z,s)),
\end{align*}
and $R(y,o)=(y,o)$. Hence $R$ is a $1$-Lipschitz retraction.
For $f\in\Lip_0(Y\times\{o\})$ define $Ef=f\circ R$. Then
\[
(Ef)(y,o)=f(y,o),
\]
and
\begin{align*}
|(Ef)(y,t)-(Ef)(z,s)|
 &=|f(y,o)-f(z,o)|\\
 &\le\|f\|_{\Lip}\,d_Y(y,z)\\
 &\le\|f\|_{\Lip}\,d((y,t),(z,s)).
\end{align*}
Thus $\|E\|\le1$. If a net $(f_\lambda)$ converges pointwise to $f$
on $Y\times\{o\}$, then for each $(y,t)\in Y\times D$,
\[
(Ef_\lambda)(y,t)=f_\lambda(y,o)
 \longrightarrow f(y,o)=(Ef)(y,t).
\]
Consequently $E$ satisfies every hypothesis of
Theorem~\ref{thm:Kaufmann}. Since $\|E\|\le1$, that theorem gives
an isomorphism
\[
U_0:\FreeSpace(Y\times D)\longrightarrow
\FreeSpace(Y\times\{o\})\oplus_1\FreeSpace(Q)
\]
satisfying
\[
\|U_0\|\,\|U_0^{-1}\|
 \le(1+\|E\|)^2\le4.
\]
If $\FreeSpace(Y\times D)\ne\{0\}$, replace $U_0$ by $U=cU_0$, where
\[
c=\left(\frac{\|U_0^{-1}\|}{\|U_0\|}\right)^{1/2}>0.
\]
Then
\begin{align*}
\|U\|
 &=c\|U_0\|=\bigl(\|U_0\|\,\|U_0^{-1}\|\bigr)^{1/2}\le2,\\
\|U^{-1}\|
 &=c^{-1}\|U_0^{-1}\|
   =\bigl(\|U_0\|\,\|U_0^{-1}\|\bigr)^{1/2}\le2.
\end{align*}
If $\FreeSpace(Y\times D)=\{0\}$, both spaces in the asserted isomorphism
are zero and the conclusion is immediate.
Finally, $Y\to Y\times\{o\}$, $y\mapsto(y,o)$, is a pointed isometry,
so $\FreeSpace(Y\times\{o\})$ is identified isometrically with $\FreeSpace(Y)$.
\end{proof}

The following is the precise form of Kalton's annular decomposition used below.

\begin{theorem}[Kalton, Lemma 4.2~\cite{Kalton}]\label{thm:Kalton}
Let $(M,0)$ be a pointed metric space, and for $k\in\Integers$ put
\[
A_k=\{0\}\cup\{p\in M:2^{k-1}\le d(p,0)\le2^{k+1}\}.
\]
There exist bounded linear operators $T_k:\FreeSpace(M)\to\FreeSpace(A_k)$ such that, for every $\nu\in\FreeSpace(M)$,
\begin{equation}\label{eq:Kalton}
\sum_{k\in\Integers}\|T_k\nu\|_{\FreeSpace(A_k)}\le72\|\nu\|_{\FreeSpace(M)},
\qquad \sum_{k\in\Integers}j_kT_k\nu=\nu.
\end{equation}
Here $j_k:\FreeSpace(A_k)\to\FreeSpace(M)$ is the canonical linear isometry and the reconstruction series converges absolutely in norm.
\end{theorem}

\begin{lemma}\label{lem:dyadic}
Let $(Y,y_0)$ and $(D,o)$ be pointed metric spaces. For every $k\in\Integers$ put
\[
D_k=\{o\}\cup
\{t\in D:2^{k-1}\le d_D(t,o)\le2^{k+1}\}.
\]
There exist bounded linear operators
\[
\begin{aligned}
S:&\ \FreeSpace(Y\times D)\longrightarrow
 \left(\bigoplus_{k\in\Integers}\FreeSpace(Y\times D_k)\right)_{\ell_1},\\
J:&\ \left(\bigoplus_{k\in\Integers}\FreeSpace(Y\times D_k)\right)_{\ell_1}
 \longrightarrow\FreeSpace(Y\times D)
\end{aligned}
\]
satisfying
\begin{equation}\label{eq:localbounds}
JS=\Id_{\FreeSpace(Y\times D)},\qquad
\|S\|\le288,\qquad\|J\|\le4.
\end{equation}
In particular,
\[
\FreeSpace(Y\times D)\cc
\left(\bigoplus_{k\in\Integers}\FreeSpace(Y\times D_k)\right)_{\ell_1}.
\]
\end{lemma}
\begin{proof}
Set
\[
Q=(Y\times D)/(Y\times\{o\}),\qquad
Q_k=(Y\times D_k)/(Y\times\{o\})\quad(k\in\Integers).
\]
Write $\pi$ and $\pi_k$ for the quotient maps and $*$ for the
collapsed point in each quotient. For all $y,z\in Y$ and $t,s\in D_k$,
Lemma~\ref{lem:collapse} gives
\begin{align*}
d_{Q_k}(\pi_k(y,t),\pi_k(z,s))
 &=\min\{d_Y(y,z)+d_D(t,s),\,d_D(t,o)+d_D(s,o)\}\\
 &=d_Q(\pi(y,t),\pi(z,s)).
\end{align*}
Hence $\pi_k(y,t)\mapsto\pi(y,t)$ is a well-defined pointed isometry
of $Q_k$ onto a subset of $Q$.
Moreover, for $t\in D$,
\[
\begin{aligned}
2^{k-1}\le d_Q(\pi(y,t),*)\le2^{k+1}
&\iff 2^{k-1}\le d_D(t,o)\le2^{k+1}\\
&\iff t\in D_k\setminus\{o\}.
\end{aligned}
\]
Thus we identify $Q_k$ with
\[
Q_k=\{*\}\cup\{q\in Q:2^{k-1}\le d_Q(q,*)\le2^{k+1}\}.
\]
Theorem~\ref{thm:Kalton}, applied to $Q$, gives bounded linear maps
$T_k:\FreeSpace(Q)\to\FreeSpace(Q_k)$ and canonical linear isometries
$j_k:\FreeSpace(Q_k)\to\FreeSpace(Q)$ such that
\[
\sum_{k\in\Integers}\|T_k\nu\|\le72\|\nu\|,\qquad
\sum_{k\in\Integers}j_kT_k\nu=\nu
\quad(\nu\in\FreeSpace(Q)).
\]

For $a\in\FreeSpace(Y)$ and $\nu\in\FreeSpace(Q)$, set
\[
\bigl(S_0(a,\nu)\bigr)_k=
\begin{cases}
(a,T_0\nu),&k=0,\\
(0,T_k\nu),&k\ne0.
\end{cases}
\]
Using the above estimate for $\sum_{k\in\Integers}\|T_k\nu\|$,
\begin{align*}
\|S_0(a,\nu)\|_{\ell_1}
 &=\|a\|+\sum_{k\in\Integers}\|T_k\nu\|\\
 &\le\|a\|+72\|\nu\|\\
 &\le72(\|a\|+\|\nu\|).
\end{align*}
Thus $S_0$ is a bounded linear operator from
$\FreeSpace(Y)\oplus_1\FreeSpace(Q)$ into
$\bigl(\bigoplus_{k\in\Integers}[\FreeSpace(Y)\oplus_1\FreeSpace(Q_k)]\bigr)_{\ell_1}$,
with $\|S_0\|\le72$.

For $a_k\in\FreeSpace(Y)$ and $\nu_k\in\FreeSpace(Q_k)$ satisfying
$\sum_{k\in\Integers}(\|a_k\|+\|\nu_k\|)<\infty$, put
\[
J_0\bigl((a_k,\nu_k)_{k\in\Integers}\bigr)
=\left(a_0,\sum_{k\in\Integers}j_k\nu_k\right).
\]
This series converges absolutely in $\FreeSpace(Q)$, since
\[
\sum_{k\in\Integers}\|j_k\nu_k\|
=\sum_{k\in\Integers}\|\nu_k\|<\infty.
\]
Moreover,
\begin{align*}
\left\|J_0\bigl((a_k,\nu_k)_k\bigr)\right\|
 &=\|a_0\|+\left\|\sum_{k\in\Integers}j_k\nu_k\right\|\\
 &\le\|a_0\|+\sum_{k\in\Integers}\|\nu_k\|\\
 &\le\sum_{k\in\Integers}(\|a_k\|+\|\nu_k\|).
\end{align*}
Therefore $J_0$ is bounded from the latter $\ell_1$-sum into
$\FreeSpace(Y)\oplus_1\FreeSpace(Q)$, and $\|J_0\|\le1$. Finally,
\begin{align*}
J_0S_0(a,\nu)
 &=\left(a,\sum_{k\in\Integers}j_kT_k\nu\right)\\
 &=(a,\nu).
\end{align*}
Thus
\begin{equation}\label{eq:intermediatesplit}
J_0S_0=\Id_{\FreeSpace(Y)\oplus_1\FreeSpace(Q)},\qquad
\|S_0\|\le72,\qquad\|J_0\|\le1.
\end{equation}

We now use Lemma~\ref{lem:collapse}. It gives isomorphisms
\[
\begin{aligned}
U:&\ \FreeSpace(Y\times D)\longrightarrow\FreeSpace(Y)\oplus_1\FreeSpace(Q),\\
U_k:&\ \FreeSpace(Y\times D_k)\longrightarrow\FreeSpace(Y)\oplus_1\FreeSpace(Q_k)
\quad(k\in\Integers)
\end{aligned}
\]
satisfying
\begin{equation}\label{eq:Ubounds}
\|U\|,\ \|U^{-1}\|,\ \|U_k\|,\ \|U_k^{-1}\|\le2
\qquad(k\in\Integers).
\end{equation}
In the following formulas,
$\bigoplus_{k\in\Integers}U_k$ denotes the coordinatewise operator
\[
(\mu_k)_{k\in\Integers}\longmapsto(U_k\mu_k)_{k\in\Integers}
\]
between the corresponding $\ell_1$-sums. Its inverse is
$\bigoplus_{k\in\Integers}U_k^{-1}$. Indeed,
\[
\begin{aligned}
\sum_{k\in\Integers}\|U_k\mu_k\|
 &\le2\sum_{k\in\Integers}\|\mu_k\|,\\
\sum_{k\in\Integers}\|U_k^{-1}(a_k,\nu_k)\|
 &\le2\sum_{k\in\Integers}(\|a_k\|+\|\nu_k\|).
\end{aligned}
\]
Consequently,
\begin{equation}\label{eq:directsumbounds}
\left\|\bigoplus_{k\in\Integers}U_k\right\|\le2,\qquad
\left\|\bigoplus_{k\in\Integers}U_k^{-1}\right\|\le2.
\end{equation}
Define
\[
S=\left(\bigoplus_{k\in\Integers}U_k^{-1}\right)S_0U,
\qquad
J=U^{-1}J_0\left(\bigoplus_{k\in\Integers}U_k\right).
\]
These operators have exactly the domains and codomains stated in the
lemma. By \eqref{eq:intermediatesplit},
\begin{align*}
JS
 &=U^{-1}J_0\left(\bigoplus_k U_k\right)
   \left(\bigoplus_k U_k^{-1}\right)S_0U\\
 &=U^{-1}J_0S_0U
 =U^{-1}U
 =\Id_{\FreeSpace(Y\times D)}.
\end{align*}
Using \eqref{eq:intermediatesplit}, \eqref{eq:Ubounds}, and
\eqref{eq:directsumbounds}, we obtain
\[
\begin{aligned}
\|S\|
 &\le\left\|\bigoplus_kU_k^{-1}\right\|\|S_0\|\|U\|
 \le2\cdot72\cdot2=288,\\
\|J\|
 &\le\|U^{-1}\|\|J_0\|\left\|\bigoplus_kU_k\right\|
 \le2\cdot1\cdot2=4.
\end{aligned}
\]
\end{proof}

\subsection{Cantor--Bendixson derivatives and ranks}
We recall the Cantor--Bendixson derivatives and their transfinite
iterations as in \cite[Definition~6.10]{Kechris}.
\begin{definition}\label{def:CB}
For a closed set $F\subset\Real$, let $F'$ denote its set of accumulation points.
The transfinite derivatives of $F$ are defined by
\[
F^{(0)}=F,\qquad F^{(\alpha+1)}=(F^{(\alpha)})',\qquad
F^{(\lambda)}=\bigcap_{\beta<\lambda}F^{(\beta)}
\]
for every nonzero limit ordinal $\lambda$. Let $\omega_1$ denote the first
uncountable ordinal. For a nonempty countable compact set $K\subset\Real$, write
\[
\rho(K)=\min\{\alpha<\omega_1: K^{(\alpha)}\text{ is finite}\}.
\]
A set $P\subset\Real$ is perfect if it is closed and has no isolated points;
we allow $P=\varnothing$. The existence of this minimum is recalled in Lemma~\ref{lem:CBfacts}.
\end{definition}

The following form of the Cantor--Bendixson theorem follows from
\cite[Theorem 6.11 and the discussion following Definition 6.12]{Kechris}.
\begin{theorem}[Cantor--Bendixson]\label{thm:CB}
Let $F\subset\Real$ be closed. Then there exists a countable ordinal
$\gamma<\omega_1$ such that
\[
F^{(\alpha)}=F^{(\gamma)}\qquad(\alpha\ge\gamma).
\]
Moreover, $F^{(\gamma)}$ is perfect, and
\[
F\text{ is countable}\quad\Longleftrightarrow\quad
F^{(\gamma)}=\varnothing.
\]
\end{theorem}

\begin{lemma}\label{lem:CBfacts}
Let $K\subset\Real$ be nonempty, countable and compact. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item The ordinal $\rho(K)<\omega_1$ is well defined and
\[
0<|K^{(\rho(K))}|<\infty,\qquad K^{(\rho(K)+1)}=\varnothing.
\]
\item If $E\subset K$ is nonempty and compact, then
\[
E^{(\alpha)}\subset K^{(\alpha)}\quad\text{for every ordinal }\alpha,
\qquad \rho(E)\le\rho(K).
\]
\item If $E\subset K$ is nonempty and compact and
$E^{(\alpha)}=\varnothing$ for some ordinal $\alpha>0$, then
$\rho(E)<\alpha$.
\item If $E\subset K$ is nonempty and compact and $o$ is an isolated
point of $E$, then
\[
E^{(\alpha)}\subset K^{(\alpha)}\setminus\{o\}
\qquad\text{for every ordinal }\alpha>0.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
By Theorem~\ref{thm:CB}, there exists a countable ordinal
$\gamma<\omega_1$ such that $K^{(\gamma)}=\varnothing$.
Hence the minimum $\rho(K)<\omega_1$ exists and
$K^{(\rho(K))}$ is finite.
It is nonempty. Indeed, if $K^{(\rho(K))}=\varnothing$, the ordinal
$\rho(K)>0$ cannot be a limit ordinal, because the preceding nonempty
compact derivatives form a decreasing family with the finite intersection
property. Thus $\rho(K)=\beta+1$ for some $\beta$, and
$K^{(\beta)}$ is a nonempty compact set with empty derivative. Hence
$K^{(\beta)}$ is finite, contrary to the minimality of $\rho(K)$.
Since $K^{(\rho(K))}$ is finite, its derivative is empty. This proves (i).

For (ii), $A\subset B$ implies $A'\subset B'$. Taking derived sets
at successor stages and intersections at limit stages therefore gives,
by transfinite induction,
\[
E^{(\alpha)}\subset K^{(\alpha)}\qquad\text{for every ordinal }\alpha.
\]
In particular $E^{(\rho(K))}$ is finite, and hence $\rho(E)\le\rho(K)$.

For (iii), set $\beta=\rho(E)$. By (i), $E^{(\beta)}\ne\varnothing$.
If $\alpha\le\beta$, then
\[
\varnothing\ne E^{(\beta)}\subset E^{(\alpha)}=\varnothing,
\]
a contradiction. Thus $\beta<\alpha$.

Finally, if $o$ is isolated in $E$, then $o\notin E^{(1)}$.
For every $\alpha>0$, the decreasing property of the derivatives and (ii) give
\[
E^{(\alpha)}\subset E^{(1)},\qquad E^{(\alpha)}\subset K^{(\alpha)}.
\]
Consequently $E^{(\alpha)}\subset K^{(\alpha)}\setminus\{o\}$,
which proves (iv).
\end{proof}

\begin{theorem}[Kania--K\k{a}kol, Theorem A~\cite{KK}]\label{thm:KKA}
Let $M$ be a metric space containing a bi-Lipschitz copy of $C\times T$,
where $C\subset\Real$ is closed with positive Lebesgue measure and $T$ is a
metric space containing a subspace homeomorphic to $\{0,1\}^{\mathbb N}$.
The metric on this Cantor subspace is arbitrary, provided that it induces
the Cantor topology. The product $C\times T$ is equipped with the metric
\[
d_2((x,t),(y,s))=\bigl(|x-y|^2+d_T(t,s)^2\bigr)^{1/2}.
\]
Then $\FreeSpace(M)$ fails Kwapie\'{n}'s property $(K)$.
\end{theorem}

We also use the fact that every uncountable closed subset of $\Real$
contains a compact subspace homeomorphic to $\{0,1\}^{\mathbb N}$;
see \cite[Corollary 6.5]{Kechris}.

\section{Strong weak compact generation of mixed products}\label{sec:swcg}

\begin{lemma}\label{lem:rankreduction}
Let $K\subset\Real$ be a nonempty countable compact set, and put
\[
\alpha=\rho(K)>0,\qquad m=|K^{(\alpha)}|.
\]
Fix $o\in K^{(\alpha)}$. For $k\in\Integers$ define
\[
K_k=\{o\}\cup\{t\in K:2^{k-1}\le|t-o|\le2^{k+1}\}.
\]
Each $K_k$ is a nonempty countable compact set, and
\[
\FreeSpace(\Real\times K)\cc\left(\bigoplus_{k\in\Integers}\FreeSpace(\Real\times K_k)\right)_{\ell_1}.
\]
Moreover,
\[
K_k^{(\alpha)}\subset K^{(\alpha)}\setminus\{o\}
\qquad(k\in\Integers),
\]
and, for every $k\in\Integers$, either
\[
\rho(K_k)<\alpha,
\]
or
\[
\rho(K_k)=\alpha\qquad\text{and}\qquad |K_k^{(\alpha)}|<m.
\]
\end{lemma}
\begin{proof}
Each $K_k$ is a closed subset of $K$, contains $o$, and is countable.
Hence $K_k$ is nonempty, countable and compact. Lemma~\ref{lem:dyadic},
applied with $Y=\Real$, $D=K$ and distinguished point $o$, gives the
complemented embedding.

For $t\in K_k\setminus\{o\}$ one has $|t-o|\ge2^{k-1}>0$.
Thus $o$ is isolated in $K_k$. Lemma~\ref{lem:CBfacts}(iv) gives
$K_k^{(\alpha)}\subset K^{(\alpha)}\setminus\{o\}$. In particular,
\[
|K_k^{(\alpha)}|\le|K^{(\alpha)}\setminus\{o\}|=m-1<m.
\]
By Lemma~\ref{lem:CBfacts}(ii), $\rho(K_k)\le\rho(K)=\alpha$.
The asserted alternatives follow.
\end{proof}

\begin{theorem}\label{thm:compactfibres}
For every nonempty countable compact set $K\subset\Real$, the Banach
space $\FreeSpace(\Real\times K)$ is SWCG.
\end{theorem}
\begin{proof}
For each countable ordinal $\alpha<\omega_1$, let $P(\alpha)$ be the
assertion that $\FreeSpace(\Real\times K)$ is SWCG for every nonempty countable compact set
$K\subset\Real$ satisfying $\rho(K)=\alpha$.
We prove $P(\alpha)$ by transfinite induction on $\alpha$.

If $\alpha=0$, then every $K$ with $\rho(K)=0$ is finite.
Hence $\FreeSpace(\Real\times K)$ is SWCG by Lemma~\ref{lem:finite}, and $P(0)$ holds.

Let $\alpha>0$ and assume $P(\beta)$ for every $\beta<\alpha$.
For each positive integer $m$, let $Q(m)$ be the assertion that
$\FreeSpace(\Real\times K)$ is SWCG for every nonempty countable compact set $K\subset\Real$
satisfying $\rho(K)=\alpha$ and $|K^{(\alpha)}|=m$.
We prove $Q(m)$ by induction on $m$.

Suppose first that $m=1$, and let $K$ satisfy
$\rho(K)=\alpha$ and $K^{(\alpha)}=\{o\}$.
Lemma~\ref{lem:rankreduction} gives nonempty countable compact
sets $K_k$ such that
\[
\FreeSpace(\Real\times K)\cc\left(\bigoplus_{k\in\Integers}\FreeSpace(\Real\times K_k)\right)_{\ell_1}
\]
and, since $K_k^{(\alpha)}\subset K^{(\alpha)}\setminus\{o\}$ by
Lemma~\ref{lem:rankreduction},
\[
K_k^{(\alpha)}\subset K^{(\alpha)}\setminus\{o\}
=\varnothing\qquad(k\in\Integers).
\]
Lemma~\ref{lem:CBfacts}(iii) implies $\rho(K_k)<\alpha$ for every $k$.
By the transfinite induction hypothesis, each $\FreeSpace(\Real\times K_k)$ is SWCG.
Proposition~\ref{prop:standard}(iii)--(iv) then shows that $\FreeSpace(\Real\times K)$ is SWCG.
Thus $Q(1)$ holds.

Now let $m\ge2$ and assume $Q(1),\ldots,Q(m-1)$.
Let $K\subset\Real$ be nonempty, countable and compact with
\[
\rho(K)=\alpha,\qquad |K^{(\alpha)}|=m.
\]
By Lemma~\ref{lem:rankreduction},
\[
\FreeSpace(\Real\times K)\cc\left(\bigoplus_{k\in\Integers}\FreeSpace(\Real\times K_k)\right)_{\ell_1},
\]
where, for every $k\in\Integers$, either
\[
\rho(K_k)<\alpha,
\]
or
\[
\rho(K_k)=\alpha,\qquad |K_k^{(\alpha)}|<m.
\]
In the first case, $\FreeSpace(\Real\times K_k)$ is SWCG by $P(\rho(K_k))$.
In the second case, Lemma~\ref{lem:CBfacts}(i) gives
\[
1\le |K_k^{(\alpha)}|<m,
\]
and $\FreeSpace(\Real\times K_k)$ is SWCG by $Q(|K_k^{(\alpha)}|)$.
Thus every $\FreeSpace(\Real\times K_k)$ is SWCG. By Proposition~\ref{prop:standard}(iii),
their countable $\ell_1$-sum is SWCG. By Proposition~\ref{prop:standard}(iv),
its complemented subspace $\FreeSpace(\Real\times K)$ is SWCG. Hence $Q(m)$ holds.

Induction on $m$ gives $Q(m)$ for every positive integer $m$.

By Lemma~\ref{lem:CBfacts}(i), every nonempty countable compact set
$K$ of rank $\alpha$ satisfies $0<|K^{(\alpha)}|<\infty$.
Thus $P(\alpha)$ holds. Transfinite induction proves $P(\alpha)$
for every $\alpha<\omega_1$, as required.
\end{proof}

\begin{theorem}\label{thm:characterization}
For every nonempty $D\subset\Real$, the following conditions are equivalent:
\[
\begin{aligned}
\mathrm{(i)}\quad&\overline D\text{ is countable};\\
\mathrm{(ii)}\quad&\FreeSpace(\Real\times D)\text{ is SWCG};\\
\mathrm{(iii)}\quad&\FreeSpace(\Real\times D)\text{ has Kwapie\'{n}'s property }(K).
\end{aligned}
\]
\end{theorem}
\begin{proof}
\emph{(i)$\Rightarrow$(ii).}
By invariance of Lipschitz-free spaces under completion, we have
\[
\FreeSpace(\Real\times D)\cong\FreeSpace(\Real\times\overline D)
\qquad\text{linearly and isometrically}.
\]
We may therefore assume that $D$ is closed.
Fix $o\in D$ and, for each $k\in\Integers$, put
\[
D_k=\{o\}\cup\{t\in D:2^{k-1}\le |t-o|\le2^{k+1}\}.
\]
Each $D_k$ is nonempty and countable. Since $D$ is closed, $D_k$ is
closed in $\Real$; moreover,
\[
D_k\subset[o-2^{k+1},o+2^{k+1}].
\]
Thus $D_k$ is compact. Theorem~\ref{thm:compactfibres} implies
that each $\FreeSpace(\Real\times D_k)$ is SWCG. By Lemma~\ref{lem:dyadic},
\[
\FreeSpace(\Real\times D)\cc\left(\bigoplus_{k\in\Integers}\FreeSpace(\Real\times D_k)\right)_{\ell_1}.
\]
Proposition~\ref{prop:standard}(iii)--(iv) gives that $\FreeSpace(\Real\times D)$ is SWCG.

\emph{(ii)$\Rightarrow$(iii).}
This is Proposition~\ref{prop:standard}(v).

\emph{(iii)$\Rightarrow$(i).}
Suppose that $\overline D$ is uncountable. By the perfect set theorem,
there is a compact set $T\subset\overline D$ homeomorphic to
$\{0,1\}^{\mathbb N}$; see \cite[Corollary 6.5]{Kechris}.
The inclusion
\[
[0,1]\times T\longrightarrow\Real\times\overline D
\]
is bi-Lipschitz when the domain has the Euclidean product metric and
the codomain has the sum metric: for $a,b\ge0$,
\[
(a^2+b^2)^{1/2}\le a+b\le\sqrt2\,(a^2+b^2)^{1/2}.
\]
Since $[0,1]$ is closed and has positive Lebesgue measure,
Theorem~\ref{thm:KKA}, applied with $C=[0,1]$,
shows that $\FreeSpace(\Real\times\overline D)$ fails property $(K)$.
By invariance under completion,
$\FreeSpace(\Real\times D)\cong\FreeSpace(\Real\times\overline D)$ linearly and isometrically,
so $\FreeSpace(\Real\times D)$ also fails property $(K)$. This proves the contrapositive.
\end{proof}

Theorem~\ref{thm:characterization} also yields the following nonembedding result.

\begin{corollary}\label{cor:nonembedding}
Let $D,E\subset\Real$ be nonempty. If $\overline D$ is countable and
$\overline E$ is uncountable, then
\[
\FreeSpace(\Real\times E)\not\hookrightarrow \FreeSpace(\Real\times D).
\]
In particular, $\FreeSpace(\Real\times D)$ and $\FreeSpace(\Real\times E)$ are not isomorphic as Banach spaces.

\end{corollary}
\begin{proof}
By Theorem~\ref{thm:characterization}, $\FreeSpace(\Real\times D)$ is SWCG, whereas
$\FreeSpace(\Real\times E)$ fails property $(K)$. Suppose that
$T:\FreeSpace(\Real\times E)\to \FreeSpace(\Real\times D)$ is an isomorphic embedding.
Its range $T(\FreeSpace(\Real\times E))$ is a closed subspace of $\FreeSpace(\Real\times D)$ and hence has
property $(K)$ by Proposition~\ref{prop:standard}(v).
As property $(K)$ is invariant under Banach-space isomorphisms,
$\FreeSpace(\Real\times E)$ has property $(K)$, a contradiction.
\end{proof}

\section{Banach-space isomorphism classes}
\label{sec:nonisomorphic}

Let $\mathcal K$ denote the family of all nonempty compact subsets of
$[0,1]$, equipped with the Hausdorff metric $d_H$. Since $[0,1]$ is
compact, $(\mathcal K,d_H)$ is complete and totally bounded, and hence
compact \cite[Theorems~4.25 and~4.26]{Kechris}. In particular,
$\mathcal K$ is a Polish space.

Recall that a subset of a Polish space is \emph{analytic} if it is the
continuous image of a Polish space
\cite[Definition~14.1]{Kechris}. A \emph{standard Borel space} is a
measurable space whose $\sigma$-algebra is generated by a Polish
topology \cite[Definition~12.5]{Kechris}. Analytic subsets of standard
Borel spaces are defined using any such Polish topology; the definition
is independent of the choice \cite[Definition~14.5]{Kechris}. We use
that analytic sets are closed under countable unions and Borel
preimages \cite[Proposition~14.4]{Kechris}.

Put $\Delta=\{0,1\}^{\mathbb N}$, and let $\mathrm{SB}$ be the family
of all closed linear subspaces of $C(\Delta)$. Its \emph{Effros--Borel
structure} is the $\sigma$-algebra generated by
\[
 \{E\in\mathrm{SB}:E\cap V\ne\varnothing\},
 \qquad V\subset C(\Delta)\text{ open}.
\]
With this structure, $\mathrm{SB}$ is a standard Borel space
\cite[Proposition~2.2]{Bossard}.

We recall the descriptive-set-theoretic facts needed below. Let
\[
 \mathcal U=\{K\in\mathcal K:K\text{ is uncountable}\},\qquad
 \mathcal C=\{K\in\mathcal K:K\text{ is countable}\}.
\]
By Hurewicz's theorem \cite[Theorem~27.5]{Kechris}, $\mathcal U$ is
analytic but not Borel. If its complement
$\mathcal C=\mathcal K\setminus\mathcal U$ were also analytic, then
Souslin's theorem \cite[Theorem~14.11]{Kechris} would imply that
$\mathcal U$ is Borel, a contradiction. Consequently,
\[
 \mathcal C\text{ is not analytic in }\mathcal K.
\]
On the other hand, Bossard's theorem
\cite[Proposition~2.7(i)]{Bossard} states that the isomorphism
relation
\[
 \mathcal R=\{(E,F)\in\mathrm{SB}\times\mathrm{SB}:E\cong F\}
\]
is analytic in the product standard Borel space
$\mathrm{SB}\times\mathrm{SB}$.

\begin{theorem}\label{thm:many-nonisomorphic}
The number of Banach-space isomorphism classes in the family
\[
 \bigl\{\FreeSpace(\Real\times K):K\subset[0,1]\text{ is nonempty,
 countable, and compact}\bigr\}
\]
satisfies
\begin{equation}\label{eq:cardinality-section4}
 \aleph_1\le
 \left|\bigl\{\FreeSpace(\Real\times K):K\in\mathcal C\bigr\}/\cong\right|
 \le 2^{\aleph_0}.
\end{equation}
\end{theorem}

\begin{proof}
We take $\FreeSpace(\Real\times[0,1])$ with base point $(0,0)$. For each
$K\in\mathcal K$, let $a_K=\min K$ and set
\[
 Z_K=\overline{\operatorname{span}}
 \bigl\{\delta_{(q,t)}-\delta_{(0,a_K)}:
 q\in\mathbb Q,\ t\in K\bigr\}
 \subset\FreeSpace(\Real\times[0,1]).
\]
The inclusion of $\Real\times K$ into $\Real\times[0,1]$ is an isometric
embedding. By the standard linearization of isometric embeddings and
the canonical change-of-base-point isometry, the assignment
\[
 \begin{aligned}
 \FreeSpace(\Real\times K)&\longrightarrow\FreeSpace(\Real\times[0,1]),\\
 \delta_{(x,t)}&\longmapsto
 \delta_{(x,t)}-\delta_{(0,a_K)}
 \end{aligned}
\]
defines a linear isometric embedding, where the base point of
$\Real\times K$ is $(0,a_K)$. Its range is $Z_K$, since
$\mathbb Q\times K$ is dense in $\Real\times K$. Thus
\[
 \FreeSpace(\Real\times K)\cong Z_K
 \qquad\text{linearly and isometrically}.
\]

We prove that
\[
 \begin{aligned}
 \mathcal K&\longrightarrow
 \{E\subset\FreeSpace(\Real\times[0,1]):E\text{ is a closed linear subspace}\},\\
 K&\longmapsto Z_K
 \end{aligned}
\]
is Borel measurable, where the codomain carries the Effros--Borel
$\sigma$-algebra generated by
$\{E:E\cap U\ne\varnothing\}$ for open
$U\subset\FreeSpace(\Real\times[0,1])$.
Fix such an open set $U$, and let $K_0\in\mathcal K$ satisfy
$Z_{K_0}\cap U\ne\varnothing$. By the definition of $Z_{K_0}$
and the openness of $U$, there exist $m\ge1$, coefficients
$c_1,\ldots,c_m\in\Real$, rational numbers $q_1,\ldots,q_m$, and
$t_1,\ldots,t_m\in K_0$ such that
\[
 v=\sum_{j=1}^m c_j
 \bigl(\delta_{(q_j,t_j)}-\delta_{(0,a_{K_0})}\bigr)\in U.
\]
Choose $\varepsilon>0$ with
$B_{\FreeSpace(\Real\times[0,1])}(v,\varepsilon)\subset U$.
For $K\in\mathcal K$, put $r=d_H(K,K_0)$. By the definition of
the Hausdorff metric and compactness of $K$, for each $j$ we can
choose $t_j'\in K$ satisfying $|t_j'-t_j|\le r$. Moreover,
$|a_K-a_{K_0}|\le r$.

It follows that
\[
 v_K=\sum_{j=1}^m c_j
 \bigl(\delta_{(q_j,t_j')}-\delta_{(0,a_K)}\bigr)\in Z_K
\]
satisfies, by the identity
$\|\delta_p-\delta_{p'}\|=d(p,p')$,
\begin{align*}
 \|v_K-v\|_{\FreeSpace(\Real\times[0,1])}
 &\le \sum_{j=1}^m |c_j|
 \bigl(|t_j'-t_j|+|a_K-a_{K_0}|\bigr)\\
 &\le 2d_H(K,K_0)\sum_{j=1}^m|c_j|.
\end{align*}
Consequently, $v_K\in U$ whenever
\[
 d_H(K,K_0)<
 \frac{\varepsilon}{2\bigl(1+\sum_{j=1}^m|c_j|\bigr)}.
\]
Since $v_K\in Z_K$, the set
\[
 \{K\in\mathcal K:Z_K\cap U\ne\varnothing\}
\]
is open in $\mathcal K$. Hence the map $K\mapsto Z_K$ is Borel
measurable.

Since $\FreeSpace(\Real\times[0,1])$ is separable, there exists a linear
isometric embedding
\[
 J:\FreeSpace(\Real\times[0,1])\longrightarrow C(\Delta).
\]
Its range is closed; hence $J(Z_K)\in\mathrm{SB}$ for every
$K\in\mathcal K$. For every open $V\subset C(\Delta)$, we have
\[
 \begin{aligned}
 &\{K\in\mathcal K:J(Z_K)\cap V\ne\varnothing\}\\
 &\qquad=\{K\in\mathcal K:Z_K\cap J^{-1}(V)\ne\varnothing\}.
 \end{aligned}
\]
Because $J$ is continuous, $J^{-1}(V)$ is open in
$\FreeSpace(\Real\times[0,1])$. The preceding paragraph thus shows that
\[
 \begin{aligned}
 \mathcal K&\longrightarrow\mathrm{SB},\\
 K&\longmapsto J(Z_K)
 \end{aligned}
\]
is Borel measurable, with the Hausdorff-metric Borel $\sigma$-algebra
on $\mathcal K$ and the Effros--Borel structure on $\mathrm{SB}$.

Fix $K_0\in\mathcal K$. The map
\[
 \begin{aligned}
 \mathcal K&\longrightarrow\mathrm{SB}\times\mathrm{SB},\\
 K&\longmapsto\bigl(J(Z_K),J(Z_{K_0})\bigr)
 \end{aligned}
\]
is Borel measurable. Since $\mathcal R$ is analytic, its Borel
preimage
\[
 \begin{aligned}
 \mathcal A_{K_0}
 &:=\{K\in\mathcal K:
 \FreeSpace(\Real\times K)\cong\FreeSpace(\Real\times K_0)\}\\
 &=\{K\in\mathcal K:
 (J(Z_K),J(Z_{K_0}))\in\mathcal R\}
 \end{aligned}
\]
is analytic in $\mathcal K$, since
$\FreeSpace(\Real\times K)$ is linearly isometric to $Z_K$ for each $K$.

Suppose that the spaces $\FreeSpace(\Real\times K)$ with $K\in\mathcal C$ have
at most countably many isomorphism classes. Choose representatives
$\FreeSpace(\Real\times K_n)$ with $K_n\in\mathcal C$, repeating them if only
finitely many classes occur. Theorem~\ref{thm:characterization}
and the invariance of SWCG under Banach-space isomorphisms give
\[
 \mathcal C
 =\{K\in\mathcal K:\FreeSpace(\Real\times K)\text{ is SWCG}\}
 =\bigcup_{n=1}^{\infty}\mathcal A_{K_n}.
\]
Each $\mathcal A_{K_n}$ is analytic, so their countable union is
analytic. This contradicts the fact that $\mathcal C$ is not analytic.
Hence there are at least $\aleph_1$ isomorphism classes.
Finally, $\mathcal K$ is compact metrizable and therefore has
cardinality at most $2^{\aleph_0}$, yielding the asserted upper bound.
\end{proof}

\Needspace{8\baselineskip}
\begin{remark}\label{rem:onedimensional-many-classes}
By Godard's theorem \cite{Godard}, $\FreeSpace(K)$ is linearly isometric to
$\ell_1$ for every infinite countable compact set $K\subset[0,1]$.
In contrast, Theorem~\ref{thm:many-nonisomorphic} gives at least
$\aleph_1$ Banach-space isomorphism classes among the spaces
$\FreeSpace(\Real\times K)$ with such sets $K$. Indeed, finite sets contribute
at most countably many classes, because any two nonempty finite
sets of the same cardinality are bi-Lipschitz equivalent.
All these mixed-product spaces are SWCG by
Theorem~\ref{thm:characterization}.
\end{remark}

\begin{corollary}
\label{cor:intermediate-isomorphism-classes}
Let $A\subset\Real$ be nonempty and suppose that $\overline A$ is
countable. Then there exist at least $\aleph_1$ pairwise
non-isomorphic Lipschitz-free spaces of the form $\FreeSpace(\Real\times D)$,
where $D\subset\Real$ is nonempty, countable, and closed, such that
\[
 \FreeSpace(\Real\times A)\cc\FreeSpace(\Real\times D)\cc\FreeSpace(\Real^2),
\]
while
\[
 \FreeSpace(\Real\times D)\not\cong\FreeSpace(\Real\times A)
 \quad\text{and}\quad
 \FreeSpace(\Real\times D)\not\cong\FreeSpace(\Real^2).
\]
Here $\cc$ denotes an isomorphic embedding onto a complemented
subspace. If $A$ is bounded, the sets $D$ may be chosen compact.
\end{corollary}

\begin{proof}
Since Lipschitz-free spaces are invariant under completion, we may
replace $A$ with $\overline A$ and assume that $A$ is a nonempty
countable closed subset of $\Real$. In particular, $A\ne\Real$.
Choose $u<v$ such that
\[
 \operatorname{dist}(A,[u,v])>0.
\]
For each $K\in\mathcal K$, set
\[
 D_K=A\cup\bigl(u+(v-u)K\bigr).
\]
The set $D_K$ is closed, since $A$ is closed and
$u+(v-u)K$ is compact. Since $A$ is countable and $v-u>0$,
\[
 D_K\text{ is countable}\quad\Longleftrightarrow\quad K\in\mathcal C.
\]

We first establish the complemented embeddings. Fix $a\in A$ and
define $r:D_K\to A$ by
\[
 r(t)=
 \begin{cases}
 t,&t\in A,\\
 a,&t\in u+(v-u)K.
 \end{cases}
\]
The definition is unambiguous because
$A\cap\bigl(u+(v-u)K\bigr)=\varnothing$, as
$\operatorname{dist}(A,[u,v])>0$. The restriction of $r$ to $A$
is the identity. If $s,t$ lie in the same part of $D_K$, then
$|r(s)-r(t)|\le |s-t|$. For $s\in A$ and
$t\in u+(v-u)K\subset[u,v]$, we have
\[
\begin{aligned}
 |r(s)-r(t)|
 &=|s-a|\\
 &\le |s-t|+|t-a|\\
 &\le |s-t|+\max\{|u-a|,|v-a|\}\\
 &\le
 \left(1+\frac{\max\{|u-a|,|v-a|\}}
 {\operatorname{dist}(A,[u,v])}\right)|s-t|.
\end{aligned}
\]
Thus $r$ is a Lipschitz retraction. For the sum metric, the map
\[
 \Real\times D_K\longrightarrow\Real\times A,
 \qquad (x,t)\longmapsto(x,r(t))
\]
is Lipschitz, fixes $(0,a)$, and restricts to the identity on
$\Real\times A$. Its linearization is a bounded left inverse to the
linear isometric embedding induced by the inclusion
$\Real\times A\subset\Real\times D_K$. Hence
\[
 \FreeSpace(\Real\times A)\cc\FreeSpace(\Real\times D_K).
\]

By \cite[Proposition~2.1]{Kaufmann}, there is a
bounded linear extension operator
\[
 E:\Lip_0(\Real\times D_K)\longrightarrow\Lip_0(\Real^2)
\]
which preserves pointwise convergence and satisfies
\[
 (Ef)(x,t)=f(x,t)\qquad((x,t)\in\Real\times D_K).
\]
Here both spaces carry the Euclidean metric and the common base
point $(0,a)$. Since $E$ preserves pointwise convergence, it is
weak$^*$-continuous on norm-bounded sets, hence weak$^*$-continuous
by the Krein--\v{S}mulian theorem (see
\cite[Section~2.1]{Kaufmann}). Thus
\[
 E^*\bigl(\FreeSpace(\Real^2)\bigr)\subset\FreeSpace(\Real\times D_K).
\]
For every $f\in\Lip_0(\Real\times D_K)$ and $(x,t)\in\Real\times D_K$,
\[
\begin{aligned}
 \langle f,E^*\delta_{(x,t)}\rangle
 &=\langle Ef,\delta_{(x,t)}\rangle
 =(Ef)(x,t)\\
 &=f(x,t)=\langle f,\delta_{(x,t)}\rangle.
\end{aligned}
\]
Identifying $\FreeSpace(\Real\times D_K)$ with its canonical closed subspace
of $\FreeSpace(\Real^2)$, we obtain
\[
 \left.E^*\right|_{\FreeSpace(\Real\times D_K)}
 =\Id_{\FreeSpace(\Real\times D_K)}.
\]
Hence the restriction of $E^*$ to $\FreeSpace(\Real^2)$ is a bounded left
inverse to the canonical inclusion, proving that
$\FreeSpace(\Real\times D_K)$ is complemented in $\FreeSpace(\Real^2)$ for the
Euclidean metric. Since
\[
\begin{aligned}
 \bigl((x-y)^2+(t-s)^2\bigr)^{1/2}
 &\le |x-y|+|t-s|\\
 &\le\sqrt2\,\bigl((x-y)^2+(t-s)^2\bigr)^{1/2},
\end{aligned}
\]
the identity maps induce isomorphisms that intertwine the canonical
inclusions. Consequently, the complemented embedding also holds
for the sum metric:
\[
 \FreeSpace(\Real\times D_K)\cc\FreeSpace(\Real^2).
\]

We next show that the family $\{D_K:K\in\mathcal K\}$ contains
uncountably many Banach-space isomorphism classes when
$K\in\mathcal C$. Give $\Real^2$ and each $\Real\times D_K$ the common
base point $(0,a)$. The inclusion $\Real\times D_K\subset\Real^2$
induces a linear isometric embedding, whose closed range is
\[
 \overline{\operatorname{span}}
 \{\delta_{(q,t)}:q\in\mathbb Q,\ t\in D_K\}
 \subset\FreeSpace(\Real^2,(0,a)).
\]
We identify $\FreeSpace(\Real\times D_K)$ with this closed subspace of the
fixed separable Banach space $\FreeSpace(\Real^2,(0,a))$.

For $K,L\in\mathcal K$, we estimate the extended Hausdorff
distance between $D_K$ and $D_L$. Let $t\in D_K$. If $t\in A$, then $t\in D_L$, so
$\operatorname{dist}(t,D_L)=0$. Otherwise,
$t=u+(v-u)k$ for some $k\in K$, and hence
\[
\begin{aligned}
 \operatorname{dist}(t,D_L)
 &\le(v-u)\operatorname{dist}(k,L)\\
 &\le(v-u)d_H(K,L).
\end{aligned}
\]
Thus
\[
 \sup_{t\in D_K}\operatorname{dist}(t,D_L)
 \le(v-u)d_H(K,L).
\]
Interchanging $K$ and $L$ gives the reverse estimate.
Therefore, with the extended Hausdorff distance on closed,
possibly unbounded sets,
\[
 d_H(D_K,D_L)\le(v-u)d_H(K,L).
\]

We prove that the map
\[
K\longmapsto\FreeSpace(\Real\times D_K)
\]
is Effros--Borel measurable, where each free space is identified with
its canonical closed subspace of $\FreeSpace(\Real^2,(0,a))$.
Let $U\subset\FreeSpace(\Real^2,(0,a))$ be open. We show that
\[
\{K\in\mathcal K:\FreeSpace(\Real\times D_K)\cap U\ne\varnothing\}
\]
is open in $\mathcal K$.

Fix $K_0\in\mathcal K$ such that
$\FreeSpace(\Real\times D_{K_0})\cap U\ne\varnothing$.
By density of finite linear combinations and openness of $U$,
there are $m\ge1$, $c_j\in\Real$, $q_j\in\mathbb Q$, and
$t_j\in D_{K_0}$ such that
\[
 w=\sum_{j=1}^m c_j\delta_{(q_j,t_j)}\in U.
\]
Choose $\varepsilon>0$ such that
$B_{\FreeSpace(\Real^2)}(w,\varepsilon)\subset U$.

For each $K\in\mathcal K$, since $D_K$ is a nonempty closed
subset of $\Real$, we can choose $t'_j\in D_K$ satisfying
\[
\begin{aligned}
 |t'_j-t_j|
 &=\operatorname{dist}(t_j,D_K)\\
 &\le d_H(D_{K_0},D_K)\\
 &\le(v-u)d_H(K,K_0),\qquad 1\le j\le m.
\end{aligned}
\]
Then
\[
 w_K=\sum_{j=1}^m c_j\delta_{(q_j,t'_j)}
 \in\FreeSpace(\Real\times D_K)
\]
and, using $\|\delta_p-\delta_q\|=d(p,q)$,
\[
\begin{aligned}
 \|w_K-w\|
 &\le\sum_{j=1}^m |c_j|\,
   \|\delta_{(q_j,t'_j)}-\delta_{(q_j,t_j)}\|\\
 &\le(v-u)d_H(K,K_0)\sum_{j=1}^m|c_j|.
\end{aligned}
\]
Thus, if
\[
 d_H(K,K_0)<
 \frac{\varepsilon}{(v-u)(1+\sum_{j=1}^m|c_j|)},
\]
then $\|w_K-w\|<\varepsilon$, so $w_K\in U$ and hence
$\FreeSpace(\Real\times D_K)\cap U\ne\varnothing$.
Therefore every $K_0$ for which
$\FreeSpace(\Real\times D_{K_0})\cap U\ne\varnothing$ has a
neighborhood consisting of points $K$ with the same property.
It follows that
\[
 \{K\in\mathcal K:\FreeSpace(\Real\times D_K)\cap U\ne\varnothing\}
\]
is open in $\mathcal K$.
Since $U$ was arbitrary, the map
$K\mapsto\FreeSpace(\Real\times D_K)$ is Effros--Borel measurable.

As in the proof of Theorem~\ref{thm:many-nonisomorphic}, choose
a linear isometric embedding of $\FreeSpace(\Real^2,(0,a))$ into
$C(\Delta)$. The induced family of closed subspaces is
Effros--Borel measurable. Bossard's theorem therefore implies
that, for each fixed $K_0\in\mathcal K$,
\[
 \{K\in\mathcal K:
 \FreeSpace(\Real\times D_K)\cong\FreeSpace(\Real\times D_{K_0})\}
 \quad\text{is analytic in }\mathcal K.
\]
Furthermore, Theorem~\ref{thm:characterization} and the fact that
$D_K$ is countable precisely when $K\in\mathcal C$ give
\[
 \mathcal C
 =\{K\in\mathcal K:\FreeSpace(\Real\times D_K)\text{ is SWCG}\}.
\]
Suppose that only countably many isomorphism classes occur for
$K\in\mathcal C$, and choose representatives $K_n\in\mathcal C$,
repeating them if necessary. By the invariance of SWCG under
Banach-space isomorphisms,
\[
 \mathcal C=\bigcup_{n=1}^{\infty}
 \{K\in\mathcal K:
   \FreeSpace(\Real\times D_K)\cong\FreeSpace(\Real\times D_{K_n})\}.
\]
Each set on the right is analytic by the preceding paragraph, so
$\mathcal C$ would be analytic, contrary to the fact that
$\mathcal C$ is not analytic. Thus at least $\aleph_1$
Banach-space isomorphism classes occur.

For $K\in\mathcal C$, each $\FreeSpace(\Real\times D_K)$ is SWCG,
whereas $\FreeSpace(\Real^2)$ is not SWCG by
Theorem~\ref{thm:characterization}.
Therefore none of these spaces is isomorphic to $\FreeSpace(\Real^2)$.
Removing the at most one isomorphism class of
$\FreeSpace(\Real\times A)$ still leaves at least $\aleph_1$ classes.
Finally, if the original $A$ is bounded, its closure is compact,
so every $D_K$ is compact. This completes the proof.
\end{proof}

In particular, taking $A=\Integers$ in
Corollary~\ref{cor:intermediate-isomorphism-classes}, we obtain
at least $\aleph_1$ pairwise non-isomorphic Banach spaces $X$ satisfying
\[
\FreeSpace(\Real\times\Integers)\cc X\cc\FreeSpace(\Real^2).
\]
None of these spaces is isomorphic to either $\FreeSpace(\Real\times\Integers)$
or $\FreeSpace(\Real^2)$.

\begin{remark}\label{rem:Smith-problem}
Theorem~\ref{thm:many-nonisomorphic} gives at least
$\aleph_1$ Banach-space isomorphism classes among the spaces
$\FreeSpace(\Real\times K)$ with $K\subset[0,1]$ nonempty, countable and
compact. It remains open whether this family contains
$2^{\aleph_0}$ pairwise non-isomorphic spaces. This is a special
case of a broader question raised by R.~J.~Smith
\cite[Problem~3.9]{Smith2026}, which asks whether there exist
continuum many pairwise non-isomorphic Lipschitz-free spaces
over separable metric spaces. An affirmative answer for the above
family would therefore answer Smith's question affirmatively.
Under the continuum hypothesis, the lower bound $\aleph_1$ in
Theorem~\ref{thm:many-nonisomorphic} already equals $2^{\aleph_0}$;
the issue is to establish the conclusion in ZFC without this
additional assumption.
\end{remark}

\section*{AI disclosure}
The author used ChatGPT (OpenAI) as an aid in the mathematical
research and preparation of this manuscript, including the exploration
of conjectures and proof strategies, the development and examination
of mathematical arguments, and the drafting and revision of the
manuscript. The author takes responsibility for the content and
correctness of the final manuscript.

\end{document}